\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Proof of Bulín's conjecture on polymorphisms of finite oriented trees}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\sd}{\mathrm{SD}(\wedge)}
\title{Proof of Bulín's conjecture on polymorphisms of finite oriented trees}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Jakub Bulín's conjecture on oriented trees, posed as a question at the 2011 Toronto workshop on Algebra and CSPs. If a finite oriented tree has a Taylor polymorphism, its polymorphism algebra generates a congruence meet-semidistributive variety. This extends Bulín's theorem for the subclass called special trees. An affine quotient of a subalgebra would force two walks to leave a vertex along different branches and one to return before the other. Comparing the walks in every band of heights rules this out. Lean checks the theorem for idempotent polymorphisms under two algebraic hypotheses.

This work has not yet been reviewed by experts. The proofs, Lean formalization, computations, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}
\medskip
\noindent\textit{MSC 2020:} 08A70, 05C85. \textit{arXiv subject:} math.CO.

\section{Introduction}
We show that for a finite core oriented tree $T$ (all endomorphisms
invertible), one Taylor polymorphism suffices to decide homomorphisms
to $T$ by local consistency (bounded width).
This follows from Theorem~\ref{thm:main} and Barto and Kozik \cite{bk}.

Write $\Pol(T)$ for the algebra of all homomorphisms $T^n\to T$, $n\ge1$.
Its idempotent reduct retains just the operations satisfying $f(x,\ldots,x)=x$.
An idempotent operation $t$ is Taylor if for each $i$ it satisfies an identity
$t(u_1,\ldots,u_n)=t(v_1,\ldots,v_n)$ with $u_j,v_j\in\{x,y\}$ and $u_i\ne v_i$.
An algebra is Taylor if it has such a term. It is congruence
meet-semidistributive ($\sd$) if in every congruence lattice of its generated variety,
$\alpha\wedge\beta=\alpha\wedge\gamma$ implies
$\alpha\wedge(\beta\vee\gamma)=\alpha\wedge\beta$.
\begin{theorem}\label{thm:main}
For every finite oriented tree $T$, let $A$ be the idempotent reduct of
$\Pol(T)$. Then if $A$ has a Taylor operation, $A$ is $\sd$.
\end{theorem}
Section~2 transfers this to $\Pol(T)$ by Maróti and McKenzie
\cite[Theorems 1.1 and 1.2]{mm}. This answers the Toronto question
\cite{toronto}, Problem 18 in Maróti's September 24, 2011 list and
Problem 19 in Barto's September 30 update.

The list cites special triads \cite{triad} and special polyads \cite{polyad}.
These are special trees, obtained from a height-one tree by replacing arcs
with paths of equal height attaining their extrema only at the ends
\cite[Definition 3.3]{bulin}. Bulín \cite[Theorem 3.4 and Conjecture 2]{bulin}
proved the implication for special trees and conjectured it without restrictions.
Bodirsky, Bulín, Starke and Wernthaler \cite[Sections 1.2--1.3 and 7]{small}
verified the bounded-width prediction through 20 vertices. They trace the
question whether polynomial time implies bounded treewidth duality for
trees to Hell, Nešetřil and Zhu \cite[Open Problem 1]{hnz}.

Passing to a core preserves the homomorphism problem and yields
a tree \cite[Section 1.3]{small}. On cores, failure of Taylor gives
NP-completeness \cite{bjk}, while $\sd$ gives bounded width \cite{bk}
(see \cite[Theorems 4.3 and 4.4]{bulin}). Thus if $\mathrm P\ne\mathrm{NP}$,
Theorem~\ref{thm:main} gives every polynomial-time tree homomorphism problem
bounded width, equivalently bounded treewidth duality \cite{fv},
answering also Larose \cite{larose}.

\paragraph{Proof idea.}
If $A$ is Taylor but fails $\sd$, some subalgebra has a nontrivial affine quotient.
Encoding addition in a power of $T$ forces the quotient into one
neighborhood. Repeating at an outermost such neighborhood forces two
walks in $T$ to leave a vertex along different branches with one returning first.
Heights rise by one along arcs. We compare rooted paths in bands of
heights, reversing heights on shorter intervals to handle reentry.

\section{Finding a neighborhood}
By Maróti and McKenzie \cite[Theorems 1.1 and 1.2]{mm}
(see \cite[Theorem 4.2]{bulin}), for finite algebras Taylor means having
a weak near-unanimity (WNU) term, and $\sd$ means having one in every
sufficiently large arity. A WNU is idempotent of arity $n\ge2$.
On $n-1$ copies of $x$ and one $y$ its value, denoted $x\circ y$,
is independent of the slot of $y$.
Taylor terms of $\Pol(T)$ are idempotent polymorphisms, hence belong to $A$.
Conversely every WNU term of $A$ remains one of $\Pol(T)$, transferring $\sd$.
Suppose $A$ fails $\sd$ and fix an $n$-ary WNU $w$ of $A$.

Then $A$ has a nontrivial affine divisor, a quotient of a subalgebra.
Indeed, the generated variety is locally finite, so failure of $\sd$
admits type 1 or 2 by Hobby and McKenzie \cite[Theorem 9.10]{hobby}
(see also \cite[Chapter 8]{bergman}). For finite idempotent algebras Valeriote
\cite[Proposition 3.1]{val} gives a strictly simple divisor of type at most
2. By Larose, Valeriote and Zádori \cite[Proposition 2.3]{lvz} the alternatives
are a two-element projection algebra, excluded by WNU, and an affine
algebra. In the latter a term $m$ acts as $x-y+z$ on an abelian group,
and each operation is a sum of endomorphisms applied to its arguments,
with coefficients summing to the identity.

To reduce the infinite signature of $A$, enumerate the finitely many
subsets of $T$, equivalences on them and abelian group laws on their
classes. Keep $w$ and one operation witnessing failure of closure,
compatibility or linearity per invalid triple.
The reduct still fails $\sd$, since reducing any member of the original
variety gives a member of the reduced variety and congruences of an
expansion form a sublattice (joins are transitive closures of unions).
The divisor found in the reduct therefore survives expansion, including $m$.

Choose such a divisor $M$ of minimum nontrivial size, with quotient
$q:B\to M$ and $B\le A$ minimal still mapping onto $M$ under $q$.
Any subgroup invariant under all coefficients is zero or all of $M$,
since its preimage would otherwise give a smaller example.
Subalgebras of $M$ and $M^2$ are cosets by closure under $m$, with
difference subgroups invariant under coefficients by varying one input.
In particular any two distinct elements generate $M$.

Call a vertex \emph{active} if its in-neighbors or its out-neighbors
contain a subalgebra admitting a surjective homomorphism onto $M$. Choose a section $c$ of $q$.
In $T^{M^2}$ take vertices $X,Y,Z$ with entries $c(x),c(y),c(x+y)$
at $(x,y)$. Take all homomorphisms $s:T^{M^2}\to T$ fixing constant tuples. These are operations of $A$, so by linearity
\[
 q(s(Z))=q(s(X))+q(s(Y)).
\]
They form an algebra under pointwise operations. The label map
$\pi(s)=(q(s(X)),q(s(Y)))$ is a homomorphism to $M^2$. Surjectivity follows from
the coordinate projections. Choose a minimal subalgebra $S$ with $\pi(S)=M^2$.

At each vertex $p$, the labels in each nonempty fiber of $s\mapsto s(p)$
on $S$ form a coset, since fibers are subalgebras by idempotence.
Their difference subgroup $D(p)$ is independent of the fiber.
Fix one such subgroup $D$. Members of $S$ whose fiber subgroups
contain $D$ form a subalgebra. For any operation of $A$, shifting all
input labels by $d\in D$ without changing values at $p$ shifts the output
label by $d$ since the coefficients sum to the identity.
This subalgebra maps onto $M^2$, since for $s$ in the chosen fiber and
arbitrary $t\in S$, $m(s,s,t)$ has label $\pi(t)$ and varying the first
$s$ within the fiber adds all of $D$ at unchanged output value.
Use minimality and repeat for each fiber.

Now $D(X)$ lies in $V=\{0\}\times M$, so is zero or $V$ by invariance.
If zero, the $X$-value determines both labels. Yet members of $S$ with second
label zero have $X$-values forming a subalgebra mapping onto $M$, hence
all of $B$ by minimality. This forces every second label to be zero,
contrary to surjectivity. Thus $D(X)=V$ and similarly
$D(Y)=M\times\{0\}$. A subgroup $D(p)$ containing $V$ is $V$ or $M^2$
by first projection. The latter means $p$ is constant on $S$, by
minimality applied to a fiber.

Delete vertices constant on $S$. Then $X,Y,Z$ remain
in one weak component. Otherwise some component contains exactly one of
them. Splice two members of $S$ across its boundary, changing only that
one quotient value among the three. Agreement at deleted vertices
preserves arcs and fixes constant tuples, contradicting addition.

Follow a weak path from $X$ to $Y$ to the first vertex $u$ with
$D(u)\ne V$. Then $D(u)\cap V=0$ by invariance. At its predecessor $p$
fix any realized value. The resulting fiber has fixed first label and all
second labels. Its values at $u$ determine the second label by the trivial
intersection. Thus evaluation at $u$ gives a subalgebra mapping onto $M$
by the second label, in one directed neighborhood of the fixed value.
Every value at $p$ is active. At every vertex from $X$ through $p$ inclusive,
the value determines the first label.

\section{Comparing two walks}
Choose an active vertex $v$ with at most one branch of $T-v$ containing
another active vertex, by taking a leaf of their spanning subtree or the
unique active vertex. Choose $B,q$ anew in the witnessing neighborhood of
$v$, shrink $B$ as before and repeat the construction with the same $M$.
Take $R\le S$ minimal onto the first label alone. Two members $s,t$ of $R$ with
distinct first labels generate $R$, since their labels generate $M$.
Read their values along the path from $X$ through $p$, prepending $v$ to
both walks. Their first labels keep them distinct at every positive time.
Thus $s(X),t(X)\in B$ are distinct neighbors of $v$, so one branch entered lacks active vertices.
Both endpoints are active. If $p=X$ this is already impossible.
Otherwise the walk entering that branch must return to $v$.

Unique paths give $T$ integer heights $h$ increasing by one along arcs.
Matching edge directions give both walks equal heights at each time.

\paragraph{Bands.}
For integers $a<k$, take a component $K$ on heights $[a,k]$ meeting both
extremes. On either extreme identify vertices connected in $K$ after deleting
the opposite extreme. Join opposite classes admitting a \emph{crossing},
a walk between them strictly interior in between. For example, on a path
of heights $0\to1\gets0\to1\to2\gets1\gets0$ the first two zeros form one class in $[0,2]$
and the last zero another, both joined to the class at two.

The resulting graph $H$ is a tree. For $k=a+1$ it is $K$. Otherwise
contract each interior component, split each contracted vertex touching
both sides into two adjacent vertices, one per side, then contract all
edges except the new ones. This gives exactly the classes and crossings.
A simple path between extreme vertices projects to the simple path in $H$
by reading extreme visits and suppressing consecutive repetitions.
A class cannot recur across the opposite extreme, since there is a path
between the two representatives avoiding that extreme.

Both extreme sets in $K$ are subalgebras, and their operations descend
to the classes preserving incidence. To see this, synchronize two walks
between extremes by allowing backtracking. On pairs of equal-height
indices join simultaneous steps. Only corresponding endpoint pairs have
odd degree. Indeed the degree is the dot product of the two counts of
upward and downward neighbors at each index. Endpoints have counts $(1,0)$ or $(0,1)$,
interior indices $(2,0),(1,1),(0,2)$ with $(1,1)$ excluded at extremes.
Thus a path connects the odd pairs. For crossings it stays strictly
interior between them. Iterate to synchronize any finite tuple.

Synchronize walks from the inputs to a common opposite vertex. Applying
an operation gives a walk with the same height increments, anchored at
that vertex by idempotence. This proves closure, and synchronizing
crossings now proves incidence preservation. To change one input within
its class, take a nonempty connecting walk avoiding the opposite extreme
(or do nothing for equality). Pair it with a one-way walk from another
input to the opposite extreme. That opposite endpoint has no equal-height
partner. Only the ends of the connecting walk paired with the other
walk's start have odd degree. Thus the
other coordinate returns and the pair avoids the opposite extreme.
Iterate for the remaining inputs. The output walk proves compatibility.

\paragraph{Choosing roots.}
On $H$ draw an arrow from $u$ to a neighbor $p'$ if another neighbor
$z$ of $p'$ satisfies $u\circ z\ne u$. Opposite arrows would give a 4-cycle in $H$. Each changed output is adjacent to the opposite endpoint by
idempotence, and the two changed outputs are adjacent by putting the
exceptions in different WNU slots. Since $H$ has fewer edges than
vertices, it has a sink $o$. Root it there.

The endpoints $P_d$ of $d$-step walks from $o$ form a subalgebra on
their side by incidence preservation. Since $K$ meets both extremes,
$H$ has an edge, so every vertex admits a two-step backtrack.
Thus $P_d$ consists of the
vertices of depth at most $d$ of parity $d$. Moreover
\[
 x\in P_d,\quad y\in P_{d+2}\quad\Longrightarrow\quad x\circ y\in P_d.
\]
Omit the first two steps towards $y$ and apply $\circ$ along the two
walks. Their starting values combine to $o$ by the sink property.

Whenever the two walks are on the same extreme of $K$, their classes
have equal depth. This is immediate initially. Otherwise all evaluations
of $R$ there lie on that extreme since $s,t$ generate $R$. If depths
differ, write $d+2$ for the largest depth over $R$. The preimage of
$P_d$ is a nonempty proper subalgebra. Taking $\circ$ with a fixed member
of it first and any member of $R$ second stays in it. On $M$, evaluating $w$ at a single $y$ among zeros shows
that all coefficients equal the same endomorphism $L$. Idempotence
gives $nL=1$, so $L$ is invertible. Hence these outputs cover the first label, contradicting
minimality of $R$.

\section{The first return}
\begin{lemma}\label{lem:return}
Suppose two walks in a tree with unit height steps leave $v$ in different
branches, agreeing in height throughout.
Consider all bands containing the initial height.
Fix a root for each band tree
$H$ of a component containing $v$. Whenever both walks are on the same
extreme of that component, suppose their classes have equal depth. If either walk
returns to $v$, both first return at the same step.
\end{lemma}
\begin{proof}
Stop at the first return. The walks remain in separate branches except
at $v$. Either sign of height may be used. For $a$ at or below the height
of $v$ and $x$ at $a$, consider the simple path $[v,x]$. Call $x$
\emph{inside} if this path stays at or above $a$. Its \emph{record} is
the maximum height before the first drop below $a$, using the whole path if
inside. Its \emph{head} is the maximum height up to the first visit to $a$.

In a time interval with ends at $a$, list all visits to $a$.
Consecutive visits bound an excursion, positive if its interior is above
$a$. Consider intervals with the following properties for both walks.
\begin{enumerate}
\item All listed heads are the same $b$.
\item Initially both vertices are inside with record $b$.
\item At the start of any positive excursion reaching $b$, a vertex
with record $b$ is inside.
\end{enumerate}
We prove that records agree at every visit and that, at the start of
each positive excursion reaching the common record, inside status agrees.
Induct on interval length simultaneously for both signs and all levels.
A single visit is immediate.

For each walk the two rooted paths at consecutive visits have suffixes
after their common prefix contained in the excursion. Thus positive
excursions preserve inside status. A record change requires a positive
excursion reaching the larger record, with both ends inside. Indeed a
witness of the larger record must lie beyond the common prefix, which
therefore stays at or above $a$.

Test the status assertion before comparing the next records. Suppose
first that the first failure is unequal records. The preceding excursion
changed a record and hence reached the old common record, so both walks
started and finished it inside. Let $k>b$ be the larger new record,
on the first walk. Both vertices belong to the component of $v$ in
$[a,k]$. The central lower class $C$ connected to $v$ avoiding $k$
consists of inside vertices at $a$ with record below $k$. The current
classes are $X'\ne C$ and $C$, at equal depth.

Take the last earlier visit when the first walk's record was below $k$.
The next excursion raises it to at least $k$. Thus both start in $C$, by the
previous tests. Their first contacts with $k$ are neighbors $E,F$ of
$C$ at equal depth. The first walk from that contact to its present
vertex avoids $C$ by the last-visit choice. Even if it left the band,
the simple path lies in the component and avoids $C$. Hence the path
from $E$ to $X'$ avoids $C$. The second contact lies above $v$ since $k>b\ge h(v)$, and the first
walk's present vertex lies outside $C$, hence differs from $v$.
They lie in different branches, so their path passes through $v$, then meets
$a$ before $k$ by the head bound. Thus the path from $F$ to $X'$ meets
$C$. Since $C,X'$ are distinct at equal depth, the first edge from
$C$ toward $X'$ leads to its parent. So $E$ is the parent and $F$ a
child, contradicting their equal depth.

Suppose instead that just one vertex is inside before a positive excursion
reaching the common record $r$. Then $r>b$ by property 3. Let $j$ start
the current consecutive run of visits with records $r$. Both were inside
at $j$, since the preceding excursion changed records and reached $r$,
and the status test then succeeded. Take the interval from the last visit to height $r$
before $j$ to the first such visit in the offending excursion.
Both ends are internal, so this interval is shorter. Reverse heights, so we work at $r$ with bound $a$,
using minima and calling a path inside when it stays at or below $r$.

Here is the transfer in original heights. From any visit $x$ in the run
go in either time direction to $y$ at $r$ without revisiting $a$.
On $[v,x]$ the first visit to height $a$ precedes the first visit to height $r$, itself before $x$
and before any drop below $a$. The common prefix with $[v,y]$ extends
past that first visit to $a$, or the walk would revisit it. If the first visit to $r$
is lost, the replacement suffix lies on the walk and stays above $a$.
Thus the new head is $a$. If $y$ is the first visit to height $r$, the
segment stays in $[a,r]$. An inside $x$ then gives a new inside $y$ of
record $a$. For an outside $x$, the first drop below $a$ precedes any
rise above $r$ and must survive on the common prefix, giving new record
strictly below $a$.

Each visit to height $r$ in the shorter interval follows a visit to height
$a$ in the run, except the initial one, reached backwards from $j$. This proves properties
1 and 2. For property 3 apply the transfer backwards from the first visit to $a$
in each descent reaching $a$. New record $a$ forces the old vertex inside,
hence the new one inside too. Induction gives equal final records,
contradicting the transfer from the offending pair.

Finally choose the sign making the initial steps upward and take
$a=b$ the starting height. Properties 1 and 2 hold on the whole interval.
Every nonempty rooted path starts upward, so away from $v$ every visit
to $a$ has record greater than $a$. This gives property 3 and shows
that equal final records force simultaneous return.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The walks constructed above satisfy Lemma~\ref{lem:return}, yet at least
one returns and their vertices are distinct at every positive time.
This excludes the affine divisor and proves the theorem.
\end{proof}

\section{Verification and reproducibility}
Run \texttt{lake build} in the accompanying \texttt{lean} directory.
\texttt{Triad.Affine.p18} proves Theorem~\ref{thm:main} using
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}
and the two hypotheses below. The full-algebra translation (Section~2)
and core and complexity consequences (Section~1) are by hand.

For Lemma~\ref{lem:return}, \texttt{Return.Graph.together} compares
endpoints at the first return. On walks from a root representative,
give the extremes opposite colors and allow either color at each interior
visit. Depth is the least possible number of changes
(\texttt{Return.Graph.Frame.best}).
Each crossing forces a change, and a path in $H$ lifts with just those
changes by joining representatives within classes.

The first input concerns a finite idempotent algebra of finite signature
with a basic Taylor operation. If it fails $\sd$, it has an affine divisor as in
Section~2 with no proper subalgebra containing zero and a nonzero element
(\texttt{FiniteDivisorTheorem}).
This follows from Freese and Valeriote \cite[Proposition 2.1 and Theorem 4.3]{free},
since Taylor excludes projections and the divisor can be taken strictly simple.
Second, any finite digraph with a Taylor polymorphism has a WNU with
$x\circ(x\circ y)=x\circ y$ (\texttt{SpecialWNUTheorem}). Apply Barto and Kozik
\cite[Theorem 1.3]{cyclic} and Maróti and McKenzie \cite[Lemma 4.7]{mm} to the algebra with just the Taylor operation.
Its terms preserve arcs. Lean uses the Freese--Valeriote formulation
and a special WNU for convenience. Section~2 uses any WNU.

\end{document}